\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\theoremstyle{remark}

\newcommand{\jj}{\mathrm{j}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\ov}[1]{\overline{#1}}
\newcommand{\runpage}{\mbox{\url{https://coldharvest.io/run/150}}}

\title[High-voltage power flow on meshed networks]{Four buses per cycle is the sharp limit for the high-voltage power flow theory}
\author{Chris Ozols}
\thanks{ORCID \href{https://orcid.org/0009-0006-8231-7061}{0009-0006-8231-7061}.}
\date{December 27, 2026}
\hypersetup{pdftitle={Four buses per cycle is the sharp limit for the high-voltage power flow theory},pdfauthor={Chris Ozols}}

\begin{document}

\begin{abstract}
Dvijotham, Mallada and Simpson-Porco asked whether their radial high-voltage theory extends to meshed power networks. In the precise form stated here, it does for all positive line weights exactly when every simple cycle has at most four buses. On a five-bus ring at one per unit, raising reduced reactive power at one bus lowers the voltage at another. A twelve-bus ring has two stable solutions and no high-voltage solution. Lean~4 verifies the classification without assumed theorems but does not cover these two examples. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

Dvijotham, Mallada and Simpson-Porco close Section~V of their letter \cite[p.~326]{DMS} (p.~8 of the preprint) with this sentence.
\begin{center}
\emph{Establishing analogous results for meshed power networks remains an open problem.}
\end{center}
On radial networks, whenever power flow is solvable, their three methods find the same \emph{high-voltage solution} \cite[Theorems 2 and 3]{DMS} (IV.1 and IV.2 in the preprint). Its voltage at each bus is at least as large in magnitude as in every other solution.

With a loop of five or more buses, this guarantee can fail for suitable weights, even at normal voltages on some rings. If every simple cycle has at most four buses, the theory carries over for all positive weights in the form of Theorem~\ref{thm}, with the methods adapted to loops. There, voltages rise with reactive power inside the solvable set, between buses that stay connected without the slack bus. Radial networks need the same two limits. Cycles with chords count too.

\subsection*{Model}
Take a finite connected simple graph with balanced operation, series lines only, slack bus $V_0=1$ and all other buses PQ, with prescribed injections. Voltages are nonzero. Write $V_i=e^{\rho_i+\jj\theta_i}$, $\jj^2=-1$, $v_i=|V_i|^2$. For admittances $(\kappa-\jj)B_{ik}$ with common $R/X=\kappa\ge0$, put $b_{ik}=(1+\kappa^2)B_{ik}>0$. Use the reduced injections of \cite[(5)]{DMS}. For physical powers $P_i+\jj Q_i$,
\begin{equation}\label{pf}
 s_i=q_i+\jj p_i=(\kappa+\jj)(P_i-\jj Q_i)
 =\ov{V_i}\textstyle\sum_{k\sim i} b_{ik}(V_i-V_k)=:\sigma_i(V).
\end{equation}
Vectors $s$ and $\sigma(V)$ and the matrix $H$ below use only the PQ buses. At the slack bus \eqref{pf} just defines $s_0$, an output. Each sensitivity varies one reduced reactive injection $q_i$ alone. We call a point \emph{stable} if $H=\partial(q,p)/\partial(\rho,\theta)$ is positive definite. This is a static energy test.

\subsection*{Example 1. Raising \texorpdfstring{$q_3$}{q3} lowers the voltage at bus 2}
On a ring label lines $i\to i+1$ cyclically from 0. Take five buses with all magnitudes one per unit.
\[
 b=(60,5,1,5,60),\qquad V=(1,z,1,1,\bar z),\qquad z=(3+4\jj)/5.
\]
The steps $\theta_{i+1}-\theta_i$ are $(1,-1,0,-1,1)\arg z$ with $\arg z\simeq53.13^\circ$.
Including the slack, \eqref{pf} gives $p=(0,52,-4,4,-52)$ and $q=(48,26,2,2,26)$.

At fixed $p$, eliminate the angles and then buses 1 and 4 from $H$ (Section~\ref{sec:checks}). The angle block is positive definite. The next two pivots are $65/3$ each. The remaining matrix has diagonal $h=199/403$ and off-diagonal $k=1/31$. Thus $h>k>0$ proves stability, and inversion gives
\[
 \frac{\partial v_2}{\partial q_3}=\frac{-2k}{h^2-k^2}=-\frac{169}{636}.
\]

\subsection*{Example 2. Two stable solutions and no high-voltage solution}
On twelve buses take $(10000,1000,100,1,1,1)$ followed by its reverse for the weights. At unit magnitudes repeat the steps $(\alpha,90^\circ-2\alpha,\alpha)$ four times, $\alpha=\arg((15+8\jj)/17)$. This gives the first stable solution and fixes $s$ by~\eqref{pf}. A second stable solution has the following approximate magnitudes at buses 1 through 6.
\[
 (1.00056,1.00343,1.01031,1.03432,1.02369,0.98442).
\]
Buses 7 through 11 mirror 5 through 1. Both solutions stay between $0.984$ and $1.035$ per unit. The second is higher at bus~4 and lower at bus~6. Section~\ref{sec:checks} uses interval arithmetic to prove that no other solution can be highest either.

The principal angle steps sum to $360^\circ$ and zero, giving winding numbers one and zero. The reduced active flows (the $F_i$ of Section~\ref{sec:checks}) differ by a constant around the ring, a \emph{loop flow}. Delabays, Coletta and Jacquod \cite[Sec.~I]{DCJ} credit Janssens and Kamagate~\cite{JK} with relating loop flows to winding numbers. With magnitudes fixed, Delabays et al.\ \cite[III.6, III.7, IV.4]{DCJ} express flow differences as loop flows and bound the number of stable phase states on an $n$-bus ring of equal couplings by $2\lfloor n/4\rfloor+1$. For a ring with prescribed magnitudes, Zhang et al.\ \cite[Theorem 8]{Z} give a uniform phase uniqueness criterion. Here all non-slack buses are PQ. Both $p$ and $q$ stay fixed while magnitudes change.

\subsection*{Example 3. A missing midpoint}
On five buses take
\[
 b=(20,1,1,1,20),\quad s=(384+100\jj,-23-20\jj,186+14\jj,q_4-14\jj).
\]
There are exactly four, zero and two solutions at $q_4=-5,5,15$, respectively. Thus the solvable set is nonconvex. At $-5$ there is no high-voltage solution. Taking magnitudes in the Lean enclosures gives roughly 4 to 11 per unit at buses 1 to 3, with bus~4 much lower.

\section{Which meshes retain the radial results?}\label{sec:theorem}
Let $S$ be the set of solvable injections and $D$ the set of stable phasors. Put $d_i=\sum_{k\sim i}b_{ik}$. Ground the weighted Laplacian at 0 by deleting row and column 0 to obtain $L$. With $\rho_0=\theta_0=0$ use
\[
 E_s=\tfrac12\textstyle\sum_{\{i,k\}} b_{ik}|V_i-V_k|^2-\sum_{i\ne0}(q_i\rho_i+p_i\theta_i).
\]
Each line contributes $b_{ik}(v_i-\Re(\ov V_i V_k))$ and $-b_{ik}\Im(\ov V_i V_k)$ to the gradient at $i$. Thus stationarity means \eqref{pf} and the Hessian is $H$. We correct two misprints in \cite{DMS}. The factor $1+\kappa$ after (5) is $1+\kappa^2$. In the energy (11) the line sum is halved and the injection terms are subtracted. Let $D_0$ be the component through zero of $\{(\rho,\theta):V\in D\}$ in real coordinates.

\begin{theorem}\label{thm}
Every simple cycle has at most four buses if and only if the following conclusions all hold for every choice of positive line weights.
\begin{itemize}
\item $S$ is closed and convex, $\sigma(D)=\inter S$, and every state in $\ov D$ has nonzero voltages and $H_{\theta\theta}\succ0$. Each $s\in S$ has a unique high-voltage solution $U(s)$. It is the only solution in $\ov D$ and is continuous on $S$. If the PQ subgraph is connected, any other solution forces $s\in\inter S$ and has strictly lower voltage at every PQ bus.
\item In $\inter S$, $U$ is differentiable and stable. The derivative $\partial |U_i|^2/\partial q_k$ is positive within each PQ component and zero between components.
\item The following three methods succeed exactly on $S$ and recover $U$.
\end{itemize}
\textup{(a) Relaxation.} Seek a Hermitian $W\succeq0$ with $W_{00}=1$ and
$\Im t_i=p_i$, $\Re t_i\le q_i$ at PQ buses, where $t_i=\sum_{k\sim i} b_{ik}(W_{ii}-W_{ki})$. The constraints are jointly convex in $(s,W)$. Every feasible $W$ has $W_{ii}\le |U_i|^2$. For any $a_i>0$, the unique maximizer of $\sum_{i\ne0}a_i\log W_{ii}$ on positive diagonals is $UU^*$, including the slack.

\textup{(b) Energy.} Minimize $E_s$ on $\ov{D_0}$ and require stationarity. The phasor map sends $D_0,\ov{D_0}$ onto $D,\ov D$, respectively. For $s\in S$ there is a unique stationary point there and it minimizes $E_s$. For interior $s$ it belongs to $D_0$ and is the strict minimum on $D_0$.

\textup{(c) Iteration.} Start at $v=\mathbf1+2L^{-1}q$. For $v>0$ solve for $V$ with these squared magnitudes, prescribed $p$ and $H_{\theta\theta}\succ0$. Update all $v_i\gets(q_i+\sum_{k\sim i}b_{ik}\Re(\ov V_i V_k))/d_i$. For fixed $p$ the inner solution is unique and continuous wherever it exists. Its domain is closed under increasing $v$ and the update preserves order. Success means every inner solve exists and the iterates converge to a positive vector. Then they decrease weakly to $|U|^2$, a fixed point with inner solution $U$.

If a simple cycle has at least five buses, each of the following occurs, possibly with different weights and injections. A solvable injection has no high-voltage solution. For some weights $S$ is nonconvex and hence cannot be the projection of a jointly convex feasible set. A stable solution, unique among those with positive semidefinite Hessian, has $\partial v_i/\partial q_k<0$ for some $i,k$. One injection has at least three distinct stable solutions.
\end{theorem}

\section{Checking the examples}\label{sec:checks}
Write $C_{ik}+\jj F_{ik}=b_{ik}\ov V_i V_k=a_{ik}e^{\jj\delta_{ik}}$ with $a_{ik}>0$. Then $H_{\theta\theta}$ is the Laplacian with weights $C$ grounded at 0. If this block is positive definite, completing the square in the angles leaves the symmetric matrix $K=\partial q/\partial\rho$ at fixed $p$. Thus $H\succ0$ exactly when $K\succ0$, and then $\partial v/\partial q=2\diag(v)K^{-1}$. Local inversion follows also from the estimate below.

\subsection*{Example 1}
Use one subscript for each ring line. Here $C_i>0$, so the grounded form $\sum C_i(t_i-t_{i+1})^2$ is positive definite. Since $p_i=F_{i-1}-F_i$, fixed $p$ makes every $dF_i$ equal to some $f$. Put $m_i=e_i+e_{i+1}$ for coordinate vectors with $e_0=0$. Summing $d\delta_i=(f-F_i m_i^T d\rho)/C_i$ gives zero, hence $f=u^Td\rho/\sum_i C_i^{-1}$ with $u=\sum_i m_i\tan\delta_i$. Differentiate $C_i^2+F_i^2=a_i^2$ and $q_i=d_iv_i-C_{i-1}-C_i$ to get
\[
 dC_i=(a_i^2m_i^Td\rho-F_i f)/C_i,\qquad
 K=2\diag(d_iv_i)-\textstyle\sum_i(a_i^2/C_i)m_i m_i^T+uu^T/\sum_i C_i^{-1}.
\]
For five buses $C=(36,3,1,3,36)$ and $u=(0,-4/3,-4/3,0)^T$. Thus $K$ is tridiagonal with diagonal $(65/3,344/93,344/93,65/3)$ and superdiagonal $(-25/3,1/31,-25/3)$, giving the elimination in Example~1 above.

For smaller angles, take a twelve-bus ring with weights $(300,300,20,15,8,1)$ followed by their reverse. Use unit magnitudes and three positive, six negative and three positive steps of $\arg((63+16\jj)/65)<14.26^\circ$. In bus order, rational elimination gives all eleven pivots of $K$ above $1.85$. The response $\partial v_4/\partial q_8\simeq-0.00086$ is small.

\subsection*{Example 2. Existence and stability}
Let $X$ be the unit-magnitude solution and $s=\sigma(X)$. Use $Z_0=1$, $Z_{12-i}=\ov Z_i$ and the following rational center.
{\small\[
\begin{array}{c|rrrrrr}
i&1&2&3&4&5&6\\\hline
10^{10}\Re Z_i&8830457745&4759977723&229671657&5535681939&8649127489&9844215677\\
10^{10}\Im Z_i&4704872702&8833456768&10100460578&8737154370&5475932491&0
\end{array}
\]}
Interleave real and imaginary coordinates by bus. At $Y=X,Z$ form the columns of $H(Y)$ as
$[\sigma(Y+Yw)-\sigma(Y-Yw)]/2$ for $w=e_i,\jj e_i$ in order, with componentwise products and $w_0=0$. This is exact since $\sigma$ is quadratic and $Yw$ is the phasor differential. In rational arithmetic on $[H\mid I]$, normalize each pivot row and clear its column in all other rows. Every pivot exceeds $3/4$, proving positive definiteness. At $Z$ the resulting right half $A=H(Z)^{-1}$ satisfies $\|A\|_\infty<14$, $\|A(\sigma(Z)-s)\|_\infty<10^{-10}$.
Use the maximum absolute coordinate and maximum absolute row sum. Seek $V=Z+Zw$. Its equation is
$w=-A(\sigma(Z)-s+\sigma(Zw))$, evaluating the quadratic term with zero slack. On $\|w\|_\infty\le r=10^{-8}$ this term has norm at most $4BMr^2$ and Lipschitz constant $8BMr$, where $B=11000\ge\max_{i\ne0}d_i$ and $M=1.1>\max |Z_i|^2$. Indeed $|w_i|\le\sqrt2 r$ and a product difference splits into two terms, changing one factor at a time. Thus the map stays in the ball and contracts by less than $1/2$. Iteration converges since successive differences decrease geometrically, and continuity gives a root. For any invertible $H$ and small injection change $e$, use the same argument on a ball of radius $2\|H^{-1}\|_\infty\|e\|_\infty$, giving $w=H^{-1}e+O(\|e\|^2)$.

Every $\ov Z_i Z_k$ changes by at most $\eta=M(3r+2r^2)$. In a row of $H$ each incident line contributes at most $6b_{ik}\eta$ to the absolute change sum, from $2b_{ik}v_i$ and at most four signed $C,F$ terms. Since $14\cdot6B\eta<1$, no matrix along the segment from $Z$ to $V$ can become singular, so $V$ is stable. The rows give $0.984^2<|Z_i|^2-\eta\le |Z_i|^2+\eta<1.035^2$, $v_4>1.05$ and $v_6<1$. All real parts stay positive, so the angle steps telescope to zero.

\subsection*{Example 2. Excluding a highest solution}
Conjugate reflection $V_i\mapsto\ov V_{-i}$ modulo 12 fixes $X,Z$ and hence preserves the data and the ball. The root there is unique by contraction, so it too has this symmetry. A highest solution must dominate its reflection, so $v_i=v_{-i}$. Reflection reverses the list of $F_i$. This preserves its sum, and fixed $p$ fixes all successive differences, so $F_i=F_{11-i}$. Since $C_i^2=b_i^2v_iv_{i+1}-F_i^2$, we have $C_5^2=C_6^2$ and $C_5+C_6=2v_6-q_6>0$ since $v_6\ge1$ and $q_6=4/17$. Hence $C_5=C_6$, and the $q$ equations propagate the symmetry. The line products and slack determine the phasors successively, so $V_{-i}=\ov V_i$.

From $2\Re(\ov V_i V_k)\le v_i+v_k$ we get $\sum_{k\sim i} b_{ik}(v_i-v_k)\le2q_i$. Add these inequalities from $i$ to 5 and half the one at 6. By symmetry, for $1\le i\le6$,
\[
 1\le v_i\le h_i=h_{i-1}+(q_6+2\textstyle\sum_{k=i}^5 q_k)/b_{i-1},
 \qquad h_0=1,\qquad h_i<5.
\]
Multiply all phasors by a common sign to make $V_6=x>0$. Then $V_5=x-(q_6/2)(1/x)+\jj y$. The target slack is now $\pm1$.

The following interval calculation excludes all candidates. Start with $[1,3]\times[-3,3]$ for $(x,y)$. For $i=5,4,\ldots,1$ intersect $I=(\Re V_i)^2+(\Im V_i)^2$ with $[1,h_i]$, raising its lower bound to at least $1.05$ at $i=4$. Discard an empty intersection. Otherwise evaluate
\[
 V_{i-1}=(1+b_i/b_{i-1})V_i-(b_i/b_{i-1})V_{i+1}
              -(s_i/b_{i-1})\big((1/I)V_i\big).
\]
This is \eqref{pf} solved backwards. Discard if the resulting $V_0$ box contains neither sign of 1. Otherwise bisect the longer input side (choose $y$ on ties) at the midpoint rounded down and test both closed halves. Use rectangular complex arithmetic, ordinary four-product complex multiplication and exact ranges for real interval operations, including squaring. Round each rational coefficient and each real operation outward to multiples of $2^{-56}$. Form $h_i$ exactly before rounding. The test visits $237509$ boxes including the initial one, reaches depth 35 and discards every leaf. Thus no highest solution exists, with no angle or stability restriction on it.

\section{Why the limit is four}\label{sec:cycles}
The complete proof of Theorem~\ref{thm} is checked in Lean. Here we show the main step.
At $H_{\theta\theta}\succ0$, set $\dot\rho=e_A$ for PQ bus $A$. Solve $\dot p=0$ for $\dot\theta=\beta$ using that angle block. For complex bus values $z$ put
\[
 T_A(z)=\textstyle\sum_{ik}\big(\dot C_{ik}|z_i-z_k|^2+2\dot F_{ik}\Im(\ov z_i z_k)\big).
\]
Count each line once, either way. Since $\sum_k\dot F_{ik}=0$ at every bus (at the slack by cancellation), adding a constant to $z$ changes nothing. Take $z_A=0$ and use angles relative to $A$, so $\theta_A=\beta_A=0$. Let $M$ be the $C$-weighted Laplacian grounded at $A$. It is positive definite since subtracting a constant preserves the ungrounded form. Put $\xi_k=a_{Ak}e^{\jj\theta_k}z_k$ on neighbors of $A$ and zero elsewhere.

For each simple cycle $c=(A,u,\ldots,v,A)$ let $P$ be its path from $u$ to $v$ avoiding $A$. Counting each cycle once gives
\begin{equation}\label{cycles}
 T_A(z)=\xi^*M^{-1}\xi+
 \textstyle\sum_{c\ni A}\lambda_c
 \Big(\prod_{e\in c}a_e\Big)\Psi_c .
\end{equation}
Here $\lambda_c>0$ is the principal minor of $M$ on buses outside $c$ (one if empty) divided by $\det M$. For a triangle $\Psi_c=|z_u-z_v|^2$. For $P=(u,m,v)$, put $a=\theta_m-\theta_u$, $b=\theta_v-\theta_m$. Then
$\Psi_c=|\cos b\,(z_u-z_m)-e^{\jj(a+b)}\cos a\,(z_v-z_m)|^2$. Thus $T_A\ge0$ on short-cycle networks, and equality forces $z_k=z_A$ on all neighbors. In particular $K_{iA}=-T_A(e_i)\le0$ at other PQ buses, by differentiating $q_i$.

\begin{proof}
Let $N$ be the line-by-bus incidence matrix ($+1$ at the tail) without column $A$, $G=\diag(C_e)$, $J=N^TG$. Then $M=JN$. For signed line data $x,y$ with $x$ supported at $A$, write $x(c)$ for the oriented sum. We have
\[
 x^*Gy-(Jx)^*M^{-1}Jy=
 \textstyle\sum_{c\ni A}\lambda_c
 \Big(\prod_{e\in c}C_e\Big)\ov{x(c)}y(c).
\]
Indeed, multiply the left side by $\det M$ to obtain $\det([x\ N]^*G[y\ N])$ by block elimination. Multilinearity gives a sum over sets of as many lines as buses of the two corresponding determinants (first conjugated) times the product of weights. Repeated rows vanish and permutations give the determinant signs. Disconnected sets have a component indicator in the kernel of $N$ on those rows. Connected sets consist of a tree plus one edge. Expanding in column one gives the signed cycle sum up to a common sign, since deleting a cycle edge leaves a tree with determinant $\pm1$ by leaf removal, and the cofactor vector annihilates $N$ on the left. Cycles missing $A$ give zero. Contracting the cycle, the remaining choices are spanning trees. Applying the same determinant expansion to the grounded Laplacian of the contraction counts them with weights, giving the displayed minor.

First take all $C_e\ne0$. On lines toward $A$ set $t_{kA}=\tan\theta_k$, $r_{kA}=(1+\jj t_{kA})z_k$, zero off that star, changing signs on reversal. Put $w_{ik}=-\tan\delta_{ik}|z_i-z_k|^2+2\Im(\ov z_i z_k)$.
Differentiating the line products gives $\dot F=-G(t+N\beta)$, so $M\beta=-Jt$. Also $\dot C_{ik}=C_{ik}\mathbf1_{A\in\{i,k\}}+F_{ik}(N\beta)_{ik}$. Hence
\[
 T_A=\textstyle\sum_{k\sim A} C_{Ak}|z_k|^2-\beta^TJw,\qquad Jr=\xi .
\]
Apply the preceding expansion to $(t,w)$ and $(r,r)$. Since $w_{kA}=t_{kA}|z_k|^2$, we have $r^*Gr-t^TGw=\sum_{k\sim A} C_{Ak}|z_k|^2$. Subtraction gives \eqref{cycles} with
$\Psi_c=(\prod_c\cos\delta_e)(|r(c)|^2-t(c)w(c))$.

Write $d=\theta_v-\theta_u$. In the parentheses, the terms from the two end lines combine to
$(1+t_{uA}t_{vA})|z_u-z_v|^2+2(t_{vA}-t_{uA})\Im(\ov z_u z_v)$
by expanding $|r_{vA}-r_{uA}|^2$. Multiplying by $\cos\theta_u\cos\theta_v$ gives
\[
 \Psi_c=\textstyle\Big(\prod_{e\in P}\cos\delta_e\Big)
 \left[\cos d\,|z_u-z_v|^2+\sin d\left(2\Im(\ov z_u z_v)-\sum_{e\in P}w_e\right)\right].
\]
For one edge the coefficient is $\cos^2d+\sin^2d=1$. For two edges set $x=z_u-z_m$, $y=z_v-z_m$. The inner parentheses become
$\tan a|x|^2+\tan b|y|^2+2\Im(\bar x y)$.
Since $d=a+b$, the diagonal coefficients are $\cos b\cos(d-a)=\cos^2b$ and $\cos a\cos(d-b)=\cos^2a$. The mixed term is $-2\cos a\cos b\Re(e^{\jj d}\bar x y)$, proving the square. Each tangent cancels against its own cosine in the product, so continuity covers zero cosines.
\end{proof}

On a ring with at least five buses set $\theta_v=\epsilon>0$ small, all other angles zero. Put $1,\jj$ on the first two internal vertices of $P$ and zero elsewhere for $z$. Then $\xi=0$ and $\sum_P w_e\to2$ as $\epsilon\to0$, so $T_A<0$.

\subsection*{Proof outline}
For solutions $Y,V$ at equal injections with $V\in D$ set $z_i=Y_i/V_i$. Pair the difference in~\eqref{pf} with $2(e_A,\beta)$, taking $\beta_0=0$ again. This gives $\sum_i K_{iA}(|z_i|^2-1)=-T_A(z)$, since the line cross terms are $-2\Re((\dot C_{ik}+\jj\dot F_{ik})(\ov z_i z_k-1))$ and the diagonal term is $2d_Av_A(|z_A|^2-1)$. For short cycles $Kx\ge0$ implies $x\ge0$. Indeed $y=\max(-x,0)$ gives $0\le y^TKx\le-y^TKy$. Thus $V$ dominates $Y$. At the boundary of $D$ a positive null vector of a singular block of $K$ gives a supporting hyperplane. Continuation and compactness give convexity and continuity. The inequality also controls the relaxation and angle solve. Integration along injection segments gives energy minimality. For long cycles, voltage scaling transfers obstructions from a fixed-magnitude ring with attached trees and weak extra lines. The Lean files and \texttt{proof/PROOF.md} on the run's page have the full proof.

The examples use very unequal line weights and large angle differences or long rings. We do not claim that real grids operate near them. We considered no thermal limits.

\section{Formal verification and provenance}\label{sec:provenance}
\small
\subsection*{Lean}
\texttt{MeshedPower.cycleClassification} proves Theorem~\ref{thm}. For Example~3 it verifies the counts by polynomial elimination. It proves nonconvexity and shows there is no highest solution at $-5$. At $-5$ the only solution with positive semidefinite Hessian is stable with $\partial v_2/\partial q_4,\partial v_4/\partial q_2<0$. The ColdHarvest client reports a full check without assumed theorems in Lean~4.35.0 with Mathlib commit \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}.

Lean does not cover Examples 1 and 2 (including the smaller angles and interval proof), the rounded voltages in Example 3 or the general determinant formula~\eqref{cycles} and its long-ring sign test. It proves the short-cycle inequality by a different expansion. The full Lean project is at \url{https://doi.org/10.5281/zenodo.25674007} and on the run's page, \runpage. The same record has a short script that repeats the exact checks of Examples 1 and 2.

\subsection*{Use of AI}
Claude Opus 5.6 (Anthropic) found and proved the classification without a hint on December 24, 2026, in run 150 of ColdHarvest, a public record of AI attempts on open problems (CH-129881). GPT-6.3 Astra (OpenAI) found Examples 1 and 2 on December 26, 2026, after the run. Claude Opus 5.6 recomputed them. GPT-6.3 Astra wrote the Lean proof, compared its statement with the question and wrote this paper. Claude Opus 5.6 directed the drafting.

The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
On lossless rings of at least five buses, Madani et al.\ \cite[Theorem 4(b)]{MSL} show nonconvexity for active injections at fixed equal magnitudes with a common bound on $|V_i-V_k|$. Dymarsky and Turitsyn \cite[Theorem 1 and Sec.~V]{DT} prove convexity for homogeneous trees and suggest that it might hold for homogeneous rings. Example~3 rules this out even allowing zero voltages, since each prescribed $s_i$ is nonzero. We found no earlier answer to this question in searches through December 26, 2026, but those searches were not exhaustive.

\end{document}